\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Bounded rank for indecomposable half-factorial sets in elementary p-groups}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\spn}[1]{\langle #1\rangle}
\title{Bounded rank for indecomposable half-factorial sets in elementary $p$-groups}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 3, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24784424}\\
\small \href{https://github.com/6/clank-lab/tree/half-factorial-rank-v1/results/half-factorial-rank/lean}{Lean development}}
\begin{document}
\maketitle
\begin{abstract}
In 2005 Schmid asked whether an indecomposable half-factorial set in a finite elementary abelian $p$-group has rank bounded in terms of the prime $p$. The rank is the dimension of the span over the field of $p$ elements. Indecomposable means that the set cannot be partitioned into two nonempty parts whose spans meet only at zero. A minimal zero-sum sequence is a nonempty sequence, with repetitions allowed, whose sum is zero and whose proper nonempty subsequences all have nonzero sum. Half-factoriality means that every factorization of a given zero-sum sequence into minimal ones uses the same number of factors. We give an explicit rank bound whenever every minimal zero-sum sequence has length less than $2p$. At equality, the complete bipartite graphs $K_{2,n}$ give sets of unbounded rank for every prime. The cross-number criterion gives length $p$ in the half-factorial case away from zero, proving Schmid's conjecture. Whether $p-1$ suffices remains open for primes $p\ge 11$. The rank proof uses the sunflower lemma. Lean checks a general form of the concatenation lemma used in the hand proof.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

A finite elementary abelian $p$-group is a finite-dimensional vector space $V$ over $\Fp$, the field with $p$ elements. Let $S\subset V$ be nonempty. We regard a sequence over $S$ as a multiset, count length with multiplicity and write $\sigma(A)$ for the sum of its terms. A minimal zero-sum sequence (an \emph{atom} of the block monoid, in the language of factorization theory) is nonempty, has sum zero, and has no proper nonempty subsequence of sum zero. For instance, if $e,f$ are independent over $\mathbb F_3$, then $e,f,-e-f$ form an atom, as do three copies of $e$. The \emph{Davenport constant} $D(S)$ is the largest length of an atom over $S$. In any ordering of an atom, the partial sums up to but excluding the final sum, including the initial zero, are distinct. Thus $D(S)\le|\spn S|$.

The rank of $S$ is $r(S)=\dim\spn S$. Following Schmid, call $S$ \emph{indecomposable} if it has no partition into nonempty parts $A,B$ with $\spn A\cap\spn B=\{0\}$. By the dimension formula this is connectedness of the vector matroid on $S$. A \emph{circuit} is a minimal linearly dependent subset of $S$. A set is \emph{half-factorial} if every factorization of a given zero-sum sequence into atoms has the same number of factors.

Schmid asked whether indecomposable half-factorial sets have bounded rank for each prime \cite[Conjecture~6.4, p.~57]{survey}. Narkiewicz classified the binary half-factorial sets \cite{nark}, and Radziejewski and Schmid independently classified the ternary ones \cite{radz,east}. Schmid's survey collects the classifications for $p=2,3,5,7$, which give the optimal rank bound $p-1$ for these primes \cite[Theorem~6.3, pp.~56--57]{survey}. His explicit lists for the three odd primes appear in \cite[Propositions~6.2, 6.3 and 6.5]{east}. In a different direction, Plagne and Schmid determined the maximum cardinality of a half-factorial set and described the sets near that maximum \cite[Theorems~1.1 and~1.2]{plagne}. Our hypothesis concerns the lengths of atoms and applies for every cardinality of $S$.

\begin{theorem}\label{thm:rank}
For every prime $p$, every indecomposable $S$ with $D(S)<2p$ has
\[
 r(S)\le R(p):=d\,k!\,(L-1)^k,
\]
where $d,k,L$ are given in \eqref{eq:parameters}. For every prime $p$ there are indecomposable sets of arbitrarily large rank with $D(S)=2p$.
\end{theorem}

The explicit bound grows doubly exponentially, with $\log\log R(p)=\Theta(p\log p)$ as $p\to\infty$. We have not optimized it. A bound on circuit size alone would allow unbounded rank. In the graphic matroids of $K_{2,n}$ every circuit has four edges, since a simple cycle uses both vertices on the side of size two. Lemos and Oxley bound the \emph{size} of a connected matroid in terms of both its largest circuit and its largest cocircuit \cite{lemos}.

The cross number of a sequence is the sum of the reciprocals of its terms' orders, so an atom $A$ over $S$ with $0\notin S$ has cross number $|A|/p$. The criterion of Skula and Zaks \cite{skula,zaks}, stated in \cite[Theorem~4.1, p.~50]{survey}, characterizes half-factorial sets by cross number one for every atom. Geroldinger and Halter-Koch write that a set is “half-factorial if and only if $G_0$ is weakly half-factorial and $K(G_0)<2$” \cite[\S6.7, p.~415]{ghk}. Here this means that the atom cross numbers are integers and their maximum is less than two. Theorem~\ref{thm:rank} needs only the strict length bound $D(S)<2p$.

\begin{corollary}[Schmid's Conjecture 6.4]\label{cor:schmid}
The rank of every indecomposable half-factorial subset of a finite elementary abelian $p$-group is bounded in terms of $p$ alone.
\end{corollary}
\begin{proof}
An indecomposable set containing zero is $\{0\}$, of rank zero. Otherwise let $A$ be any atom. Concatenating $p$ copies of $A$ gives a factorization with $p$ factors. Grouping the $p$ copies of each occurrence together gives a factorization of the same sequence into $|A|$ atoms, since every term has order $p$. Half-factoriality gives $|A|=p$. Hence $D(S)=p<2p$, and Theorem~\ref{thm:rank} gives $r(S)\le R(p)$.
\end{proof}

The corollary settles the existence question for the remaining primes $p\ge11$. Schmid suggested $p-1$ as the optimal bound \cite[p.~57]{survey}, far below $R(p)$. To attain $p-1$ for $p>2$, take $p-1$ basis elements together with the negative of their sum. They form a circuit, and every linear relation among them has all coefficients equal. Apart from $p$ copies of a single element, an atom must therefore use each of the $p$ elements once. All atoms have length $p$, so every factorization of a zero-sum sequence of length $m$ has $m/p$ factors. A nonzero singleton attains the bound for $p=2$. Whether $p-1$ suffices remains open for primes $p\ge11$.

\section{The uniform bound}

Put
\begin{equation}\label{eq:parameters}
 d=2p-2,\qquad k=p^d,\qquad h=(p-1)(k-1)+1,\qquad L=p^{hd}+h+2 .
\end{equation}
Here $d$ bounds the dimension of a circuit span and $k$ its number of vectors. We need $h$ circuits for the final pigeonhole argument, and start with $L$ spans to extract that many independent summands in a quotient.

Circuits through a fixed element $e$ cover $S$ when $S$ is indecomposable and has at least two elements, so high rank forces many distinct spans of dimension at most $d$. Short circuits alone can occur at arbitrarily large rank, as $K_{2,n}$ shows. The sunflower lemma selects many spans with a common pairwise intersection $W$ containing $e$, and a counting argument selects $h$ of them independent modulo $W$. Each circuit supplies an atom in the quotient whose terms have nonzero sum in $W$ when read in $V$. At least $p$ of these sums agree, and Lemma~\ref{lem:concat} combines the corresponding sequences into an atom of length at least $2p$.

\begin{lemma}[The standard circuit atom]\label{lem:circuits}
Every circuit $C$ is the support of an atom in which a prescribed element of $C$ occurs once. Consequently $\dim\spn C=|C|-1\le D(S)-1$, which is at most $d$ if $D(S)<2p$.
\end{lemma}
For a circuit avoiding zero, this is the classical normalized atom $W_1$ of a simple set in Schmid's terminology \cite[Proposition~2.8]{east}, developed in \cite[\S4]{block}. The construction appears in the proof of \'Sliwa's Lemma~1(iv) \cite[p.~401]{sliwa}. Gao and Geroldinger construct it in the proof of \cite[Lemma~3.6(1), p.~599]{gao}, as does Schmid in \cite[proof of Lemma~4.3, p.~51]{survey}. In the half-factorial case it already gives the single-circuit rank bound $p-1$ \cite[Lemma~4.1 and Proposition~4.7(1)]{east}. We restate the construction to fix the multiplicities. Our new use of it combines atoms from many circuit spans.
\begin{proof}
The space of relations on $C$ is one-dimensional, and each nonzero relation uses every element. Scale one relation so that the prescribed coefficient is one. Lift each coefficient to its representative in $\{1,\ldots,p-1\}$ and use these integers as multiplicities. A nonempty zero-sum subsequence gives a nonzero relation, since all counts are less than $p$. It must use every element, so its prescribed coefficient is again one. The two normalized relations coincide, and their integer counts coincide as well. This proves minimality and hence $|C|\le D(S)$.
\end{proof}

\begin{lemma}\label{lem:spans}
Suppose $S$ is indecomposable, $D(S)<2p$ and $r(S)>R(p)$. For each $e\in S$ there are $h$ circuits through $e$ whose spans $U_1,\ldots,U_h$ contain a common subspace $W$ with $e\in W$, $W\subsetneq U_i$, and whose images $U_i/W$ form a direct sum in $V/W$.
\end{lemma}
\begin{proof}
The rank hypothesis excludes singletons, so $0\notin S$. By the common-circuit characterization of matroid connectedness, each other element belongs to a circuit with $e$ \cite[Proposition~4.1.3]{oxley}. Keep one circuit for each distinct span of a circuit through $e$. The $m$ resulting spans cover $S$, so Lemma~\ref{lem:circuits} gives $r(S)\le dm$. Each span contains at most $k$ vectors.

\begin{enumerate}
\item Since $r(S)>d\,k!\,(L-1)^k$, we have $m>k!(L-1)^k$. The distinct-set sunflower lemma (Appendix~\ref{app:sunflower}) therefore gives \emph{$L$ of these spans}, say $U'_1,\ldots,U'_L$, with $U'_i\cap U'_j=W$ whenever $i\ne j$. Their kernel $W$ is a subspace containing $e$. At most one selected span equals $W$. Discard it if present.
\item Given $j<h$ chosen spans $U_1,\ldots,U_j$, put $H=W+U_1+\cdots+U_j$. Then $\dim H\le(j+1)d\le hd$. The sets $U'_i\setminus W$ are pairwise disjoint. Each that meets $H$ contains a different point of $H\setminus W$, so fewer than $p^{hd}$ meet $H$.
\item At least $L-1>p^{hd}$ of the selected spans properly contain $W$. Some such $U$ therefore meets $H$ precisely in $W$. It is new, and $(U/W)\cap(H/W)=\{0\}$. Adding it preserves directness. Repeating this choice gives the required $h$ summands.\qedhere
\end{enumerate}
\end{proof}

\begin{lemma}\label{lem:concat}
Let $U_1/W,\dots,U_p/W$ form a direct sum in $V/W$. For each $i$ let $T_i$ be a sequence over $U_i\setminus W$ whose image in $V/W$ is an atom. If $\sigma(T_i)=x$ for every $i$, with $x\in W\setminus\{0\}$, their concatenation is an atom of length at least $2p$.
\end{lemma}
\begin{proof}
Each $T_i$ has at least two terms since its projected terms are nonzero. The sum of the concatenation is $px=0$. In any zero-sum subsequence, directness forces the terms selected from each $T_i$ to sum to zero modulo $W$. Minimality in the quotient means that the selection takes all occurrences of that block or none. Taking $a$ whole blocks gives sum $ax$. Since $x$ has order $p$, a nonempty zero-sum selection takes all $p$ blocks.
\end{proof}

\begin{proof}[Proof of the uniform bound in Theorem~\ref{thm:rank}]
Assume $D(S)<2p$ and $r(S)>R(p)$. Fix $e\in S$ and take circuits $C_1,\ldots,C_h$, their spans $U_i$ and the subspace $W$ from Lemma~\ref{lem:spans}. On each $C_i$, let $A_i$ be the atom normalized at $e$ in Lemma~\ref{lem:circuits}. Write $A_i=A_i^W B_i$, where $A_i^W$ consists of the occurrences in $W$. The set $C_i\cap W$ contains $e$ and is a proper subset of $C_i$ because $W\subsetneq U_i$. It is independent, and its coefficients in $A_i^W$ are nonzero modulo $p$. Thus $\sigma(A_i^W)\ne0$ and $\sigma(B_i)=-\sigma(A_i^W)$ belongs to $W\setminus\{0\}$.

For each $i$ the image of $B_i$ has sum zero in $V/W$. Factor it into atoms by successively removing a shortest nonempty zero-sum subsequence, retaining the original occurrence for each term. Each factor has sum in $W$ when read in $V$, and those sums add to $\sigma(B_i)\ne0$. Choose one factor for this $i$, denoting its original terms by $T_i$, with $x_i=\sigma(T_i)\ne0$. Since $\dim W<d$, there are at most $p^{d-1}-1<k$ possible nonzero values. Among our $h=(p-1)(k-1)+1\ge p$ choices, at least $p$ have the same $x_i$. Lemma~\ref{lem:concat} gives an atom of length at least $2p$ over $S$, contrary to the hypothesis.
\end{proof}

\section{Examples at equality}

For $n\ge2$, take a basis $e_0,e_1,\dots,e_n$ and set
\[
 a_i=e_i,\qquad b_i=e_0-e_i,\qquad S_n=\{a_i,b_i:1\le i\le n\}.
\]
These vectors are the columns of a reduced oriented incidence matrix of $K_{2,n}$. Orient each two-edge path from the same source to the same sink and delete the source row (Figure~\ref{fig:arms}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,scale=.82,baseline=(current bounding box.center)]
\coordinate (s) at (-2.7,0); \coordinate (t) at (2.7,0);
\foreach \y/\i in {1/1,0/2,-1/3}{
  \coordinate (m\i) at (0,\y);
  \draw[->] (s) -- node[above=1pt,sloped,fill=white,inner sep=1pt] {$a_{\i}$} (m\i);
  \draw[->] (m\i) -- node[above=1pt,sloped,fill=white,inner sep=1pt] {$b_{\i}$} (t);
  \fill (m\i) circle (2pt);
}
\fill (s) circle (2pt) node[left] {source}; \fill (t) circle (2pt) node[right] {sink};
\end{tikzpicture}
\caption{Three paths in the construction. Each path contributes the same vector $a_i+b_i=e_0$.}\label{fig:arms}
\end{figure}

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:rank}]
The set $S_n$ spans all $n+1$ basis directions. For $i\ne j$, the four elements on paths $i$ and $j$ form a circuit. Indeed, the $e_i$ and $e_j$ coordinates in a relation force equal coefficients on the two edges of each path, and the $e_0$ coordinate forces the two path coefficients to be opposites. Every pair of elements lies on such a circuit. Hence $S_n$ is indecomposable, including in characteristic two.

The $p$ copies of a single element form an atom. In any other atom let $\alpha_i,\beta_i$ be the multiplicities of $a_i,b_i$. They are less than $p$, since otherwise $p$ copies of that element would give a proper zero sum. The $e_i$ coordinates give $\alpha_i=\beta_i$ as integers. The $e_0$ coordinate says that $\sum_i\beta_i$ is a positive multiple of $p$. If it is greater than $p$, selecting exactly $p$ available pairs gives a proper zero-sum subsequence. If it equals $p$, every nonempty zero-sum selection must itself consist of a positive multiple of $p$ pairs and so must take them all. These atoms have length $2p$. Taking one pair on one path and $p-1$ on another realizes this length for every prime.
\end{proof}

\section{Formal verification}

Theorem~\ref{thm:rank} and Corollary~\ref{cor:schmid} have hand proofs. The file \texttt{Challenge.lean} defines three propositions in the namespace \texttt{HalfFactorialRank}. They are \texttt{UniformBound}, \texttt{Sharpness} and \texttt{SchmidConjecture}. All three remain unproved in Lean. The file \texttt{Petal.lean} proves \texttt{Petals.petal\_atom}, a general form of Lemma~\ref{lem:concat}. For $m$ occurrence lists $T_i$ in an additive monoid $M$ and additive maps $\varphi_i:M\to Q$, its statement is
\[
\left.
\begin{aligned}
 &\sigma(T_i)=x\ \text{for all }i,\quad \operatorname{ord}(x)=m,\\
 &\varphi_i(t)=0\quad(t\in T_j,\ j\ne i),\\
 &\varphi_i(T_i)\ \text{is an atom with nonzero terms for all }i
\end{aligned}
\right\}
\ \Longrightarrow\
\begin{gathered}
 T_1\cdots T_m\ \text{is an atom},\\[-2pt]
 |T_1\cdots T_m|\ge 2m .
\end{gathered}
\]
In an abelian group every submultiset of the terms is represented by a sublist in their original order, so list and multiset minimality agree. For Lemma~\ref{lem:concat}, compose $V\to V/W$ with the coordinate projection onto $U_i/W$ along the other summands and a complement, and include the image in $V/W$. These maps are $\Fp$-linear and hence additive.

The declaration \texttt{Petals.BinaryExample.two\_petals} checks the four-term atom of $S_2$ over $\mathbb F_2$ ($n=p=2$). Both proved declarations have empty axiom lists. The \href{https://github.com/6/clank-lab/tree/half-factorial-rank-v1/results/half-factorial-rank}{tagged public release} is in the GitHub repository \texttt{6/clank-lab}, tag \texttt{half-factorial-rank-v1}. The project directory is \nolinkurl{results/half-factorial-rank/lean}. It pins Lean 4.19.0 and Mathlib revision \nolinkurl{c44e0c8ee63ca166450922a373c7409c5d26b00b}. Run \texttt{lake build} in that directory. With the Mathlib cache in place the check takes a few seconds.

\begin{appendices}
\section{The distinct-set sunflower lemma}\label{app:sunflower}

Any family of more than $k!(L-1)^k$ distinct sets of size at most $k$ contains a sunflower with $L$ petals, for $L\ge2$. This means that $L$ sets have the same pairwise intersection $W$, called the kernel, and their differences with $W$ are the petals. This distinct-set bound is a standard refinement of the intersection theorem of Erd\H{o}s and Rado \cite[Theorem~III]{er}.

\begin{proof}
First suppose every set has size $k$ and there is no such sunflower. For $k=0$ there is at most one set. For $k>0$, a maximal pairwise disjoint subfamily has at most $L-1$ members, since $L$ disjoint sets would give a sunflower with empty kernel. Its union has at most $k(L-1)$ points and meets every member of the family. For each such point, delete it from the sets containing it. The resulting distinct $(k-1)$-sets still contain no $L$-petal sunflower, since adjoining the point to every member preserves the sunflower property. By induction there are at most $(k-1)!(L-1)^{k-1}$ of them for each point. Multiplying the two bounds gives $k!(L-1)^k$. Finally, pad any smaller sets to size $k$ using points private to each set. This preserves all pairwise intersections, so the conclusion descends to the original family.
\end{proof}

\end{appendices}

\end{document}